\documentclass{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,needspace}
\usepackage[expansion=false]{microtype}
\usepackage{xcolor}
\definecolor{ink}{HTML}{164969}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,pdfauthor={Yutong Zhang and Yaoran Yang},pdftitle={A rational series and an upper bound for regular tetrahedron packings}]{hyperref}
\usepackage{bookmark}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\RR}{\mathbb R}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\vol}{\operatorname{vol}}
\newcommand{\dd}{\mathop{}\!\mathrm{d}}
\newcommand{\dt}{\delta_T}
\newcommand{\sph}{\mathbb S^2}
\newcommand{\ov}{\overline}
\newcommand{\cP}{\mathcal P}
\newcommand{\gap}{\mathcal D}
\allowdisplaybreaks[1]
\title[Regular tetrahedron packings]{A rational series and an upper bound for regular tetrahedron packings}
\author{Yutong Zhang}
\author{Yaoran Yang}
\address{School of Mathematics, Sichuan University, Chengdu, China}
\date{December 15, 2026}
\begin{document}
\begin{abstract}
Let $\dt$ be the supremum of the upper densities of packings of $\RR^3$ by congruent regular tetrahedra. We express $\dt$ as a series of positive rational numbers. At scale $m=2^j$, the partial sum is a rational multiple of the logarithmic derivative of an independence polynomial, and the remainder is at most $20/m$. The construction gives a single packing whose volume fraction in $B(0,R)$ differs from $\dt$ by $O(R^{-1/2})$. We also prove $\dt\le 0.99999995$. The proof uses a radial weight with the same integral along every nondegenerate chord of a ball. Orthogonal projection then reduces weighted volumes of dihedral wedges to disk areas. Four inequalities for these areas are verified by integer arithmetic.
\end{abstract}
\maketitle

\section{The two bounds}
Write $B(p,r)$ for the open Euclidean ball, $\vol$ for Lebesgue volume and $\mathcal H^k$ for $k$-dimensional Hausdorff measure, normalized to agree with Euclidean volume on $k$-planes. A packing $\cP$ consists of congruent copies of a closed regular tetrahedron with pairwise disjoint interiors. For $U=\bigcup_{T'\in\cP} T'$, the supremum of the upper densities is
\[
 \dt=\sup_{\cP}\limsup_{R\to\infty}
 \frac{\vol(U\cap B(0,R))}{\vol B(0,R)}.
\]
A fixed translation changes the volume in the numerator by $O(R^2)$, by comparison with a spherical shell of bounded thickness. Orthogonal maps preserve $B(0,R)$, and dilations merely rescale $R$. Thus similarities preserve the upper density. A reflection fixing the model tetrahedron setwise allows every copy to be represented by a rotation and a translation. Each copy meeting $B(p,r)$ lies in $B(p,r+D)$, where $D$ is the diameter of one copy. Since the interiors are disjoint and have equal positive volume, the packing is locally finite.

Chen, Engel and Glotzer \cite[Theorem 1]{CEG} constructed a periodic packing of density $4000/4671$. A packing attaining $\dt$ exists by the general result surveyed in \cite{BK}. Whether $\dt=4000/4671$ remains open.

Gravel, Elser and Kallus \cite[Corollary 5.3]{GEK} bounded the uncovered fraction below by $2.6\cdot10^{-25}$ using balls centered on edges. Xiang \cite[Theorem 2]{X} reports the lower bound $8.42091720\cdot 10^{-10}$ by integrating along edges and comparing spherical caps at several radii.

\begin{theorem}\label{th:series}
For each integer $m\ge4$, put
\[
 c_m=\left(1-\frac1m\right)\left(\frac{m-2}{m+1}\right)^3 .
\]
The rational number $D_m$ defined in \eqref{eq:dm} satisfies
\begin{equation}\label{eq:main}
              D_m\le\dt\le D_m/c_m .
\end{equation}
Set $L_m=c_mD_m$. Then
\begin{equation}\label{eq:series}
 \dt=L_4+\sum_{j=2}^\infty
       \bigl(L_{2^{j+1}}-L_{2^j}\bigr).
\end{equation}
Each summand is strictly positive. After the partial sum $L_m$, $m=2^j$, the tail is at most $1-c_m^2\le20/m$.
\end{theorem}

\begin{theorem}\label{th:upper}
The supremal upper density satisfies
\begin{equation}\label{eq:upper}
     \dt\le 1-5\cdot10^{-8}=0.99999995 .
\end{equation}
\end{theorem}

In Theorem~\ref{th:series} a finite graph records overlaps among placements with centers on a cubic grid and rotations represented by integer quaternions. Periodic repetition of an independent set gives a packing.

By the periodic approximation in the proof of Theorem~\ref{th:series}, a uniform lower bound on the uncovered fraction in periodic packings suffices for Theorem~\ref{th:upper}. At a point of an edge away from the vertices, the numbers of tetrahedra meeting three concentric balls and the positions of neighboring face planes determine which disk inequality applies. The integral of a radial weight along a chord converts weighted volumes into disk areas and bounds the contribution of a single edge at an uncovered point.

\section{Conflict graphs and independence polynomials}\label{sec:series}
In this section use the tetrahedron
\[
 T=\tfrac12\operatorname{conv}\{(1,1,1),(1,-1,-1),(-1,1,-1),(-1,-1,1)\}.
\]
The origin is its center. Its volume is $1/3$, its inradius is $r_*=1/(2\sqrt3)$ and its circumradius is $\sqrt3/2$. Identify $\RR^3$ with the imaginary quaternions. A nonzero quaternion $q$ acts by the rotation $R_q x=qx\bar q/|q|^2$, and every rotation in $\mathrm{SO}(3)$ arises in this way. For $m\ge4$ put $b=9m$ and take
\[
 X_m=b^{-1}\ZZ^3\cap[1,m-1]^3,\qquad
 Q_m=\{q\in\ZZ^4:\|q\|_\infty=b\}.
\]
In the conflict graph $(V_m,E_m)$, the vertex $(x,q)\in V_m=X_m\times Q_m$ represents $x+R_qT$. Two distinct vertices are adjacent precisely when the interiors of their copies intersect. In particular, distinct labels for the same copy are adjacent.

All vertices of the copies have rational coordinates. Two copies have intersecting interiors if and only if a common point has strictly positive barycentric coordinates in both tetrahedra. Equating the two representations and requiring each set of four coordinates to sum to one gives a rational linear system. Fourier--Motzkin elimination tests real feasibility by rational operations that retain strict inequalities. Boundary contact alone creates no edge.

Let $M=|V_m|$, and let $\nu(F)$ be the number of distinct endpoints of the edges in $F$. Define
\begin{align}
 Z_m(z)&=\sum_{F\subseteq E_m}(-1)^{|F|}z^{\nu(F)}
                 (1+z)^{M-\nu(F)},\label{eq:Z}\\
 z_m&=(M+1)^m,\qquad
 D_m=\frac{z_m Z_m'(z_m)}{3m^3 Z_m(z_m)} .\label{eq:dm}
\end{align}
Counting grid points and integer quaternions gives
\[
 M=\bigl( b(m-2)+1\bigr)^3\bigl((2b+1)^4-(2b-1)^4\bigr).
\]
For $m=4$ alone the graph has $1\,161\,822\,611\,520$ vertices.

\begin{lemma}\label{lem:gibbs}
Let $a_m$ denote the independence number of this graph. Then
\[
 (1-1/m)a_m\le 3m^3D_m\le a_m.
\]
\end{lemma}
\begin{proof}
Give each vertex set $S$ weight $z^{|S|}$. For $F\subseteq E_m$, the total weight of sets containing every endpoint of the edges in $F$ is $z^{\nu(F)}(1+z)^{M-\nu(F)}$. Inclusion-exclusion therefore gives $Z_m(z)=\sum_I z^{|I|}$, summed over all independent sets, including the empty set. Thus $Z_m(z_m)\ge1$. For the law $\mu(I)=z_m^{|I|}/Z_m(z_m)$, differentiation gives $\mathbb E_\mu |I|=3m^3D_m\le a_m$. Number the vertices from $1$ to $M$ and pad the increasing list of labels in $I$ with zeros to length $a_m$. This injects the support of $\mu$ into $\{0,\ldots,M\}^{a_m}$. By Jensen's inequality the entropy satisfies
\[
 H(\mu)=\mathbb E_\mu\log(1/\mu(I))
 \le\log|\operatorname{supp}\mu|\le a_m\log(M+1).
\]
A maximum independent set contributes $z_m^{a_m}$, so
\[
 a_m\log z_m\le\log Z_m(z_m)=H(\mu)+\mathbb E_\mu|I|\log z_m .
\]
Dividing by $\log z_m=m\log(M+1)$ gives
\[
  \mathbb E_\mu |I|\ge a_m-H(\mu)/\log z_m\ge(1-1/m)a_m .\qedhere
\]
\end{proof}

\begin{lemma}\label{lem:snap}
For each copy $x+RT$ in a packing, round $(1+1/m)x$ coordinatewise to a nearest grid point $x'\in b^{-1}\ZZ^3$. One can choose $q\in Q_m$ for each copy so that the resulting tetrahedra $x'+R_qT$ form a packing.
\end{lemma}
\begin{proof}
Choose a quaternion $u$ representing $R$ with $\|u\|_\infty=1$. Round $bu$ coordinatewise to the nearest integers to obtain $q$. At least one coordinate of magnitude $b$ stays fixed, so $q\in Q_m$ and $|q-bu|\le\sqrt3/2$. For the angle $\varphi$ between $q$ and $bu$, projection onto $\RR q$ gives $\sin\varphi\le |q-bu|/|bu|$. The scalar part of $q\bar u/(|q|\,|u|)$ is $\cos\varphi$, so the half-angle formula for the relative rotation gives $\|R_q-R\|_{\rm op}=2\sin\varphi\le\sqrt3/b$. Thus for every $y\in T$ the distance from $x'+R_qy$ to $(1+1/m)x+Ry$ is at most
\[
 \frac{\sqrt3}{2b}+\frac{\sqrt3}{2}\frac{\sqrt3}{b}
       =\frac{\sqrt3+3}{18m}<\frac{r_*}{m}.
\]
Since $B(0,r_*)\subset RT$ and $RT$ is convex,
\[
 x'+R_qT\subset (1+1/m)x+RT+B(0,r_*/m)
 \subset (1+1/m)(x+RT).
\]
The sets on the right form a homothetic packing. Their subsets on the left have disjoint interiors and hence distinct labels, even when the original copies touch.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:series}]
Each copy in an independent set has its center in $[1,m-1]^3$ and circumradius less than one, so it lies in $[0,m]^3$. Repeating a maximum independent set by $m\ZZ^3$ gives a periodic packing of density $a_m/(3m^3)\le\dt$. For any full-rank period lattice, tile space by translates of a bounded fundamental parallelepiped. The cells that meet $\partial B(0,R)$ lie in a spherical shell of bounded thickness and volume $O(R^2)$. The volume fraction in the ball therefore tends to the fraction in one bounded fundamental cell.

Conversely, each closed axis-parallel cube of side $\ell=(m-2)/(1+1/m)$ contains at most $a_m$ centers of any packing. Translate the packing so that dilation by $1+1/m$ maps this cube onto $[1,m-1]^3$. The endpoints in every coordinate lie on the grid. Rounding in Lemma~\ref{lem:snap} therefore keeps these centers in $[1,m-1]^3$ and gives an independent set. Now partition space into half-open cubes of side $\ell$ parallel to the coordinate axes. A cube containing the center of a copy meeting $B(0,R)$ lies in $B(0,R+\sqrt3/2+\sqrt3\ell)$ by the triangle inequality. The number of such cubes is at most the volume of this larger ball divided by $\ell^3$. Each contributes at most $a_m/3$ to the volume estimate. Taking the upper limit for fixed $m$ and then the supremum over packings gives
\[
 \dt\le\frac{a_m}{3\ell^3}
       =\left(\frac{m+1}{m-2}\right)^3\frac{a_m}{3m^3}.
\]
Lemma~\ref{lem:gibbs} now gives
\[
 c_m\dt\le (1-1/m)\frac{a_m}{3m^3}\le D_m\le \frac{a_m}{3m^3}\le\dt ,
\]
which is \eqref{eq:main}.

By \eqref{eq:main}, $c_m^2\dt\le L_m\le c_m\dt$. To compare consecutive dyadic scales, note that
\[
 (1-1/(2m))^2>1-1/m,\qquad
 \left(\frac{2m-2}{2m+1}\right)^2-\frac{m-2}{m+1}
 =\frac{3m+6}{(2m+1)^2(m+1)}.
\]
Thus $c_{2m}^2>c_m$ and $L_{2m}\ge c_{2m}^2\dt>c_m\dt\ge L_m$. Here $\dt>0$ by \cite{CEG}. Since $1-c_m\le1/m+9/(m+1)\le10/m$,
\[
 0\le\dt-L_m\le(1-c_m^2)\dt\le 1-c_m^2\le 20/m .
\]
Telescoping over dyadic $m$ proves \eqref{eq:series}.
\end{proof}

\begin{corollary}\label{cor:pack}
There is a packing with rational vertices in the above normalization for which the covered fraction of $B(0,R)$ is $\dt+O(R^{-1/2})$.
\end{corollary}
\begin{proof}
For each $m$, consider the distribution $\mu$ of Lemma~\ref{lem:gibbs}. Decide membership in $I$ one vertex at a time. Discard choices of conditional probability zero. The present conditional mean of $|I|$ is a weighted average of the means for the remaining choices, each a ratio of finite rational sums. Choose one whose mean is at least the present mean. The resulting independent set has size at least $3m^3D_m$, so its cube has covered fraction in $[c_m\dt,\dt]$ by \eqref{eq:main} and periodic repetition.

In the annulus $4^j\le |x|<4^{j+1}$, $j\ge2$, use every cube $2^j(k+[0,1]^3)$, $k\in\ZZ^3$, contained in the annulus. Insert a translate of the pattern for $m=2^j$ in each cube. The translations are integral and the vertices remain rational. Cubes from distinct annuli have disjoint interiors.

Cut this annulus at any radius between its two boundary radii. The part of the truncated annulus outside the cubes wholly contained in it lies within $\sqrt3\,2^j$ of a bounding sphere. These layers have volume $O((4^{j+1})^2 2^j)=O(2^{5j})$, uniformly in the cut. On the whole cubes the error relative to $\dt$ times their volume is $O(2^{6j}/2^j)$ by Theorem~\ref{th:series}. For $4^J\le R<4^{J+1}$ the sum over $2\le j\le J$, including the bounded error in the central ball, is $O(2^{5J})=O(R^{5/2})$. Division by $\vol B(0,R)$ gives the claimed rate.
\end{proof}

\section{Geometry near an edge}\label{sec:geometry}
From now on the edge length is one. Write $v$ for the volume, $\theta$ for the interior dihedral angle and $\alpha$ for the fraction of the full angle around an edge, so that
\[
 v=\frac1{6\sqrt2},\qquad \theta=\arccos(1/3),\qquad \alpha=\frac{\theta}{2\pi}.
\]
A dihedral wedge is the intersection of two closed half-spaces with interior angle $\theta$. Its edge is the common line of the bounding planes. A wedge is centered in $B(p,r)$ if its edge passes through $p$. A cap is the intersection of the ball with a closed half-space. The spherical trace of a piece is the intersection of $\partial B(p,r)$ with its defining closed half-spaces. Its area fraction is its $\mathcal H^2$-measure divided by $4\pi r^2$. Pieces with disjoint interiors have spherical traces disjoint up to null sets. Indeed, a common point satisfying all inequalities strictly would give common interior points in the ball by continuity, and the plane sections of the sphere have zero area.

\begin{lemma}\label{lem:geom}
Let $0<r<0.1$. Suppose $p$ lies outside the interior of a unit-edge tetrahedron and is at distance at least $3r/\sqrt2$ from each vertex. If the tetrahedron meets $B(p,r)$, its intersection with the ball is a wedge restricted to the ball or a cap. If a wedge or a cap meets $B(p,tr)$ with $0<t\le .4$, its spherical trace covers at least the fraction
\begin{equation}\label{eq:amin}
 f(t)=\alpha-\frac{t}{2\sqrt3}+\frac{\sqrt2\,t^2}{6\pi}
\end{equation}
of $\partial B(p,r)$. For a wedge whose edge line is at distance $h<r$ from $p$, the area fraction is at least $f(h/r)$, including at $h=0$.
\end{lemma}
\begin{proof}
The first two assertions correspond to \cite[Lemmas 3.3 and 3.5]{GEK}. The four inward unit normals sum to zero, so the sum of the signed distances to the face planes, positive on the inner side, is constant. Evaluating at a vertex gives the altitude $\sqrt{2/3}$. If three planes cut the ball, write their signed distances from $p$ as $r x_i$, $1\le i\le3$. Then $|x_i|<1$ and the fourth distance is positive since $3r<\sqrt{2/3}$. Hence some $x_i\le0$. The sum of the first three normals has norm one. The sum of the corresponding distance functions is therefore $1$-Lipschitz and is nonnegative at a point of the tetrahedron in the ball. Thus $\sum_i x_i>-1$. The Gram matrix of the three normals has diagonal $1$ and off-diagonal $-1/3$. Its inverse is $\tfrac34(I+\mathbf 1\mathbf 1^{\mathsf T})$, where $\mathbf 1=(1,1,1)^{\mathsf T}$. If $A$ has the three normals as rows, then $A(p-w)=r(x_1,x_2,x_3)^{\mathsf T}$ for the common vertex $w$. It follows that
\[
 |p-w|^2=\tfrac34r^2\left(\sum_i x_i^2+\Big(\sum_i x_i\Big)^2\right).
\]
If $\sum_i x_i\le0$, the expression in parentheses is less than $4$. Otherwise write one nonpositive entry as $-y$, $0\le y<1$. The expression is then less than $2+y^2+(2-y)^2\le6$. Either case gives $|p-w|<3r/\sqrt2$, a contradiction. Every face plane missing the open ball has the ball on its inner side, since the tetrahedron meets the ball. At least one plane cuts the ball because $p$ is not an interior point. The one or two cutting planes give the asserted cap or wedge.

Translate and rescale to $p=0$ and $r=1$. For a centered wedge the fraction is $\alpha$. Fix an edge line at distance $0<t<1$ from the origin and slice the sphere by planes perpendicular to this line. On a section circle of radius $b>t$ the apex is at distance $t$ from the circle center. Measure angles from the outward radius through the apex. A ray from the apex at angle $\phi$ meets the circle at polar angle $\phi-\arcsin((t/b)\sin\phi)$ by the sine rule, modulo $2\pi$. Its derivative with respect to $\phi$ is
\[
 1-\frac{t\cos\phi}{\sqrt{b^2-t^2\sin^2\phi}}.
\]
This even, $2\pi$-periodic function increases on $[0,\pi]$, as its derivative has the sign of $\sin\phi$. Its integral over an interval of length $\theta$ is therefore least on $[-\theta/2,\theta/2]$. Thus the wedge bisected by the outward radius cuts out the shortest arc on each such circle. On sections with $b\le t$ it occupies zero arc length. In cylindrical coordinates about the parallel axis through the origin, the unit sphere has area element $\dd\psi\,\dd z$, with $\psi$ the polar angle and $z$ the height. Integrating angular lengths proves the same minimum for spherical area.

For the minimizing wedge the two inequalities are $n_i\cdot x\ge a$, with inward unit normals $n_i$, where $a=t\sin(\theta/2)=t/\sqrt3$ and $n_1\cdot n_2=-1/3$. On the latitude $n_1\cdot x=a$, write $x=a n_1+\sqrt{1-a^2}\,u$ with $u$ a unit vector in $n_1^\perp$. The component of $n_2$ in this plane has norm $\sqrt8/3$. Hence the second half-space retains the fraction
$\pi^{-1}\arccos(\sqrt{2/3}\,t/\sqrt{1-t^2/3})$
of this circle. For $0<t<1$ the two boundary circles meet transversely, so this fraction varies continuously under small changes of either offset. A spherical zone of height $\dd a$ has area $2\pi\,\dd a$. Integrating by latitudes and differentiating at the lower endpoint gives the change due to one offset. The two offsets both move at speed $1/\sqrt3$, so the area fraction $a_*(t)$ satisfies
\[
 a_*'(t)=-\frac1{\pi\sqrt3}\arccos\left(\frac{\sqrt{2/3}\,t}{\sqrt{1-t^2/3}}\right)
 \ge -\frac1{2\sqrt3}+\frac{\sqrt2\,t}{3\pi}.
\]
Here $\arccos u\le\pi/2-u$ for $0\le u\le1$. Integration from $a_*(0)=\alpha$ gives the bound for a fixed edge line. If a wedge meets $B(0,t)$, project it onto the plane through $0$ perpendicular to its edge. From a point of the projected sector of norm less than $t$, move parallel to its inward bisector until the norm reaches $t$. Placing the apex there gives a translated subsector, since the original sector is a translate of a convex cone. Its lift is a subwedge with edge distance $t$. Finally a cap meeting $B(0,t)$ covers a fraction at least $(1-t)/2$ by the spherical zone formula. For $t\le .4$ this is at least $.3$, whereas $f(t)\le\alpha<.2$.
\end{proof}

Normalize a ball to $B(0,1)$. For a piece whose interior omits the center, order the inward half-space inequalities by decreasing offset and write
\begin{equation}\label{eq:piece}
 n_1\cdot x\ge d,\qquad n_2\cdot x\ge-s,\qquad n_1\cdot n_2=-1/3,
 \qquad 0\le d\le1,\quad -d\le s\le1,
\end{equation}
with $|n_1|=|n_2|=1$. The larger offset $d$ is nonnegative because the center is outside the interior. Meeting the open ball gives $d<1$. The value $d=1$ represents the empty set. For $s\ge1$ the second constraint is redundant and $s$ can be set to $1$. A cap whose interior omits the center has this representation with $s=1$ by choosing any $n_2$ with the prescribed inner product. A centered wedge has $d=s=0$.

\begin{lemma}\label{lem:cap}
Suppose a centered wedge and two pieces of parameters $(d_i,s_i)$ have disjoint interiors in the unit ball. Then
\begin{equation}\label{eq:pair}
 \min(s_1,s_2)\le\sqrt3(d_1+d_2).
\end{equation}
\end{lemma}
\begin{proof}
Following \cite[Theorem 11]{X}, put $u=\min(s_1,s_2)$. If $u\le0$ or some $d_i\ge u$, the inequality holds. Otherwise both pieces restrict to caps in $B(0,u)$. After rescaling, their traces are spherical disks with poles $a_i$ and geodesic radii $\pi/2-\varepsilon_i$, where $\varepsilon_i=\arcsin(d_i/u)$. Since their interiors are disjoint, the spherical distance between the poles is at least $\pi-\eta$ for $\eta=\varepsilon_1+\varepsilon_2$. In the intrinsic metric of $\sph$ this is $d_{\sph}(a_1,-a_2)\le\eta$.

Suppose $\eta<\theta/2$. On a minimizing geodesic from $a_1$ to $-a_2$, take $w$ within $\varepsilon_2$ of $a_1$ and $\varepsilon_1$ of $-a_2$. The trace of the centered wedge is a spherical lune. A point $x$ on either bounding semicircle lies in neither open disk, since every neighborhood of $x$ meets the interior of the lune. Thus
\[
 d_{\sph}(x,a_1)\ge\pi/2-\varepsilon_1,\qquad
 d_{\sph}(x,-a_2)\le\pi/2+\varepsilon_2.
\]
The triangle inequality gives $|d_{\sph}(x,w)-\pi/2|\le\eta$, hence $|w\cdot x|\le\sin\eta$. On a unit semicircle the maximum of $|w\cdot x|$ is the norm of the orthogonal projection of $w$ onto its plane. Each plane therefore has a choice of unit normal within angle $\eta$ of $w$. The smaller angle between the two normal lines is $\theta>2\eta$, a contradiction.

It follows that $\varepsilon_1+\varepsilon_2\ge\theta/2$. Choose $0\le\beta_i\le\varepsilon_i$ with $\beta_1+\beta_2=\theta/2$. Then
\[
 \frac{d_1+d_2}{u}=\sum_i\sin\varepsilon_i\ge
 \sum_i\sin\beta_i\ge\sin(\theta/2)=1/\sqrt3 .\qedhere
\]
\end{proof}

\section{A weighted void integral}\label{sec:disk}
For $r>0$ and the uncovered set $V=\RR^3\setminus U$ define
\[
 K_r(y)=\begin{cases}\bigl(\pi^2\sqrt{r^2-|y|^2}\bigr)^{-1},& |y|<r,\\ 0,& |y|\ge r,\end{cases}\qquad
 \gap_p(r)=\int_V K_r(x-p)\dd x ,
\]
where $\gap_p(r)$ is the weighted volume of $V\cap B(p,r)$. A line at distance $h<r$ from the origin meets the ball in a chord of half-length $a=\sqrt{r^2-h^2}$. The integral of $K_r$ along that line is $\pi^{-2}\int_{-a}^a(a^2-z^2)^{-1/2}\dd z=1/\pi$. For $h\ge r$ it is zero. Integration over parallel lines gives total mass $r^2$.

For a piece in \eqref{eq:piece} let $E=\operatorname{span}(n_1,n_2)$ and let $\pi_E$ denote orthogonal projection. By the chord integral, the pushforward $(\pi_E)_*(K_t\,\dd x)$ is $\pi^{-1}\mathcal H^2$ restricted to $E\cap B(0,t)$. Write $F_t(d,s)$ for this normalized area of the region satisfying both inequalities in $E$. Within the ball, membership in the piece depends only on $\pi_E x$. Thus each piece can be integrated in its own normal plane.

Suppose the packing in $B(p,b)$ consists of a centered wedge and $k$ further pieces. Normalize by $x=p+by$, so $K_{bt}(by)=b^{-1}K_t(y)$ and the volume element acquires a factor $b^3$. The centered wedge contributes $\alpha t^2$ after normalization. Additivity gives
\begin{equation}\label{eq:deficit}
 D(t)=\frac{\gap_p(bt)}{b^2}=(1-\alpha)t^2-\sum_{i=1}^k F_t(d_i,s_i)\ge0,
 \qquad 0<t\le1.
\end{equation}
Here $d_i,s_i$ are the offsets after rescaling. The planar definition extends to $0\le d\le1$ and $-1\le s\le1$ without ordering the offsets. By inclusion $F_t$ is nonincreasing in $d$ and nondecreasing in $s$ on this entire rectangle.

\Needspace{14\baselineskip}
\begin{lemma}\label{lem:area}
For $0<t\le1$ define $g_t(x)=2\int_0^{\min(x,t)}\sqrt{t^2-y^2}\dd y$ for $x\ge0$, extended by oddness, and let
$h\ge0$ satisfy $h^2=(9d^2+9s^2-6ds)/8$. For $h\le t$,
\begin{equation}\label{eq:area}
 2\pi F_t(d,s)=\theta t^2+g_t(s)-g_t(d)
                  +\frac{d^2+s^2-6ds}{\sqrt8}.
\end{equation}
For $h>t$ the value of $2\pi F_t$ is
\begin{equation}\label{eq:far}
 \begin{cases}
 0,&3s\le d,\\
 2(g_t(s)-g_t(d)),&s>3d,\\
 \pi t^2-2g_t(d),&\text{otherwise}.
 \end{cases}
\end{equation}
The formulas also apply at the auxiliary rectangle corners with $d\ge0$ and $s<-d$.
\end{lemma}
\begin{proof}
Take $n_1=(1,0)$ and $n_2=(-1/3,\sqrt8/3)$ in $E$, using closed disks for the area computation. The bounding lines meet at $(d,(d-3s)/\sqrt8)$, at distance $h$ from the origin. For $h<t$, the two boundary rays run in the directions $(0,1)$ and $(\sqrt8/3,1/3)$. The polar angles of their endpoints on the circle are $\pi/2-\arcsin(d/t)$ and $\pi/2-\theta-\arcsin(s/t)$, respectively, using a continuous choice of angle along the arc. The intervening arc subtends $\theta-\arcsin(d/t)+\arcsin(s/t)$. The two straight sides have lengths
\[
 \sqrt{t^2-d^2}-(d-3s)/\sqrt8,\qquad
 \sqrt{t^2-s^2}-(3d-s)/\sqrt8 .
\]
The vector field $x\mapsto x$ on $E$ has divergence two and outward normal components $t,-d,s$ on the arc and the two straight sides, respectively. The divergence theorem gives \eqref{eq:area} upon using $g_t(x)=t^2\arcsin(x/t)+x\sqrt{t^2-x^2}$ for $|x|\le t$. Continuity covers $h=t$.

Now let $h>t$. If $d\ge t$, the first cap has zero area and all applicable expressions in \eqref{eq:far} vanish by saturation of $g_t$. Assume $d<t$. In coordinates $(X,Y)$ the region is given by
\[
 X\ge d,\qquad Y\ge(X-3s)/\sqrt8,\qquad X^2+Y^2\le t^2 .
\]
If $3s\le d$, then $(d-3s)/\sqrt8>\sqrt{t^2-d^2}$ because $h>t$. For $X\ge d$ the required lower bound for $Y$ increases and the upper semicircle decreases. The region is empty.

If $3s>d$, then $(d-3s)/\sqrt8<-\sqrt{t^2-d^2}$, so the entire first chord satisfies the second inequality strictly. When $s\ge t$ the second constraint is redundant and $2g_t(s)=\pi t^2$. For $0<s<t$ the closed cap cut off by $Y\le(X-3s)/\sqrt8$ misses the first chord. By connectedness it lies entirely on one side of $X=d$. The midpoint of its chord has first coordinate $s/3$. Thus the excluded cap lies in the first cap exactly when $s>3d$. The first cap has area $\pi t^2/2-g_t(d)$ and the excluded cap has area $\pi t^2/2-g_t(s)$. Subtraction in the nested case gives \eqref{eq:far}.
\end{proof}

\section{The finite tests}\label{sec:tests}
Terminating decimals denote exact rationals. For a list $w$ of pairs $(t,\lambda)$, with radius $t$ and signed weight $\lambda$, set $w[D]=\sum_{(t,\lambda)\in w}\lambda D(t)$. The two lists are
\begin{align*}
 w_3={}&\bigl((.25,-.005),(.30,-.008),(.55,.346),(.85,-.986),(1,.654)\bigr),\\
 w_4={}&\bigl((.20,-.065),(.30,.103),(.35,.382),(.70,-.948),(1,.515)\bigr).
\end{align*}
Both signs enter the estimates for individual pieces. Since $D(t)\ge0$, a lower bound for $w[D]$ remains valid after the negative terms are dropped.

\Needspace{12\baselineskip}
\begin{lemma}\label{lem:tests}
In the unit ball fix a centered wedge and take additional wedges or caps of the form \eqref{eq:piece}, with all interiors pairwise disjoint. Represent caps by $s=1$ and define $D$ by the right side of \eqref{eq:deficit}.
\begin{enumerate}
\item With at most two other pieces, $D(1)\ge .074$.
\item With exactly three other pieces, all satisfying $d\le .336$ and $s\le .80$, one has $w_3[D]\ge .009$.
\item With exactly four other pieces, all satisfying $d\le .25$ and $s\le .60$, one has $w_4[D]\ge .0015$.
\item With a distinguished cap and at most three further pieces, if all these pieces including the cap have $d\le .42$, then $D(.70)\ge .010$.
\end{enumerate}
\end{lemma}

\begin{proof}
The file \texttt{disk\_certificate.cpp} checks the inequalities below with the integer bounds of Appendix~\ref{sec:integer}.

For the first assertion, complete the list to two pieces with empty caps $d=s=1$. Order them so that $s_1\ge s_2$ and write $d,e$ for their first offsets. Lemma~\ref{lem:cap} gives $s_2\le\sqrt3(d+e)$. Since $\sqrt3<1.733$, monotonicity bounds $F_1(d,s_1)+F_1(e,s_2)$ by
\[
 F_1(d,1)+F_1(e,\min(1,1.733(d+e))).
\]
Partition $[0,1]^2$ into squares of side $.001$. Use the lower endpoints for the first offsets $d$ and $e$. In $d+e$ use the upper endpoints and round the resulting second parameter up to a multiple of $1/20000$. The largest upper bound for the sum is $.72905301<1-\alpha-.074$. Equation~\eqref{eq:deficit} gives the result.

For $k=3,4$, put $b_3=.009$ and $b_4=.0015$. On a rectangle $[d_0,d_1]\times[s_0,s_1]$, monotonicity gives $\lambda F_t(d,s)\le\lambda U_t(\lambda)$, where
\[
 U_t(\lambda)=
 \begin{cases} F_t(d_0,s_1),&\lambda>0,\\
 F_t(d_1,s_0),&\lambda<0.
 \end{cases}
\]
Rectangles with $d_1+s_1<0$ miss the region $s\ge-d$. The required inequality on each remaining rectangle is
\begin{equation}\label{eq:dual}
 k\sum_{(t,\lambda)\in w_k}\lambda U_t(\lambda)
 \le (1-\alpha)\sum_{(t,\lambda)\in w_k}\lambda t^2-b_k .
\end{equation}
By $s\ge-d$, the two parameter ranges are contained in $[0,.336]\times[-.336,.80]$ and $[0,.25]\times[-.25,.60]$, respectively. Start from these rectangles. If the directed bounds do not establish \eqref{eq:dual}, split a longer side at its midpoint rounded toward zero in units of $1/20000$. Ties favor the $d$-side. All retained leaves satisfy \eqref{eq:dual}. Thus the signed sum for each piece is at most $1/k$ times the right side, even when the pieces belong to different rectangles. Summing over the $k$ pieces in \eqref{eq:deficit} gives $w_k[D]\ge b_k$.

For the last assertion let $\varepsilon=.0005$ and $L=4000$. Partition $[0,.42]^2\times[-.42,1]$ into closed cubes of side $\varepsilon$ with disjoint interiors. Write $c,d,s$ for the lower endpoints of a cube containing the distinguished cap offset and the two parameters of one further piece, in that order. By \eqref{eq:piece} and Lemma~\ref{lem:cap} applied to the cap and that piece, only cubes satisfying
\[
 s+\varepsilon\ge-d-\varepsilon,\qquad
 s\le 1.733(d+c+2\varepsilon)
\]
need be retained. For each fixed cap interval assign to each retained parameter square the integer $q$ and the bound $z$ given by
\[
 q=\left\lfloor L\,\underline F_1(d+\varepsilon,s)\right\rfloor,\qquad
 z=\ov F_{.70}(d,s+\varepsilon).
\]
Underlines and overlines denote lower and upper bounds from Appendix~\ref{sec:integer}. By monotonicity, $q/L$ is at most the actual contribution at radius $1$, and $z$ is at least the actual contribution at radius $.70$. For integers $0\le i\le L$ let $B(i)$ be the maximum of $0$ and all values $z$ with $q\le i$. Since $D(1)\ge0$, $\alpha>.19591327$ and the cap contributes at least $\underline F_1(c+\varepsilon,1)$ at radius $1$, the sum of the integers $q$ is at most
\[
 Q=\left\lfloor L\bigl(1-.19591327-\underline F_1(c+\varepsilon,1)\bigr)\right\rfloor.
\]
Pad the list of pairs $(q,z)$ with $(0,0)$ to length three and order by nondecreasing $q$. If the first two integers are $i,j$, the third lies between $j$ and $Q-i-j$. Since $B$ is nondecreasing, the total contribution at radius $.70$, apart from the centered wedge, is at most
\[
 \ov F_{.70}(c,1)+
 \max_{0\le i\le j\le Q-i-j}\bigl[B(i)+B(j)+B(Q-i-j)\bigr].
\]
The admissible squares increase by inclusion as $c$ increases, so the maxima defining $B$ can be updated cumulatively. Over all cap intervals the displayed expression is at most $.38369946<(1-\alpha)(.70)^2-.010$. Thus $D(.70)\ge .010$.
\end{proof}

\section{From local deficits to a density bound}\label{sec:global}
\subsection{Length away from vertices}
Let $\Lambda$ be a full-rank period lattice of a packing, with half-open fundamental parallelepiped $C$ of volume $W$. Take as representatives the $n$ tetrahedra with centers in $C$. Denote their $6n$ edges by $\mathcal E$, indexing each edge by its tetrahedron even when two edges coincide. For each edge $e$ remove a length $.16$ at each end and let $G_e$ be the set of points of the remaining closed segment at distance at least $.04$ from every packing vertex. Call the points of $G_e$ good points of $e$.

\begin{lemma}\label{lem:length}
The retained length per period satisfies $\sum_{e\in\mathcal E}\mathcal H^1(G_e)\ge2n$.
\end{lemma}
\begin{proof}
Following \cite[Section 3.1]{X}, fix an indexed vertex $w$ and consider the length removed by $B(w,.04)$. Two trimmed edges of one tetrahedron are at least $.16$ apart. For adjacent edges, points at distances $a,b\ge .16$ from the common vertex have squared distance $(a-b)^2+ab\ge .16^2$. For opposite edges the common perpendicular joins their midpoints and has length $1/\sqrt2$. Thus $B(w,.04)$ meets at most one trimmed edge of each tetrahedron. It misses all the trimmed edges of the tetrahedron of $w$, since the incident ones start at distance $.16$ and the others lie in the opposite face.

At a point of the trimmed segment, the distances to the two face planes not containing the edge are at least $.16\sqrt{2/3}$, by linear interpolation of signed distance along the edge. If $B(w,.04)$ meets this segment, the inward signed distance of $w$ from either plane is at least $.16\sqrt{2/3}-.04>.09$. In $B(w,.09)$ the tetrahedron therefore coincides with its dihedral wedge.

Let $h$ be the distance from $w$ to this edge line. At most $2\sqrt{.04^2-h^2}$ of the segment lies in $B(w,.04)$. By the fixed-line bound of Lemma~\ref{lem:geom} its wedge covers a fraction at least $f(h/.09)\ge\alpha-h/(.18\sqrt3)$ of $\partial B(w,.09)$. The tetrahedron of $w$ cuts out a spherical triangle with three angles $\theta$, since its opposite face is at distance $\sqrt{2/3}$. The spherical excess formula gives the fraction $\omega=(3\theta-\pi)/(4\pi)$. The remaining traces have total area fraction at most $1-\omega$. Bounding the loss per unit area fraction gives a total loss of at most
\[
 (1-\omega)\max_{0\le h\le .04}
 \frac{2\sqrt{.04^2-h^2}}{\alpha-h/(.18\sqrt3)}
 =\frac{.08(1-\omega)}{\sqrt{\alpha^2-(.04/(.18\sqrt3))^2}}<.52 .
\]
Indeed $\alpha>.04/(.18\sqrt3)$, and the derivative of the quotient has the sign of $.04^2/(.18\sqrt3)-\alpha h$. Its maximum occurs at $h=.04^2/(.18\sqrt3\,\alpha)$.

Sum the deleted lengths over pairs of indexed vertices and trimmed edges, modulo simultaneous translation by $\Lambda$. Each orbit has one representative with edge in $\mathcal E$ and one with vertex in a chosen tetrahedron. The latter count gives at most $4n(.52)$ in all. Overlapping deletions only reduce the length removed from an edge. The retained length is therefore at least $[6(.68)-4(.52)]n=2n$.
\end{proof}

\subsection{Choosing a test at each point}
Fix $R_0=.01885$ and a point $p\in G_e$. Every neighborhood of $p$ meets the interior of the tetrahedron of $e$, so $p$ lies in the interior of no tetrahedron. All vertices are at distance at least $.04>3R_0/\sqrt2$. By Lemma~\ref{lem:geom} the pieces in $B(p,R_0)$ are wedges or caps. The two face planes containing $e$ give a centered wedge. For $0<u\le1$ let $N(u)$ count the tetrahedra meeting $B(p,uR_0)$, including this one. Set
\[
 u_3=.02688,\qquad u_4=.08,\qquad u_5=.32 .
\]
Suppose $N(u_4)\ge5$. Then $N(u_5)=5$. Otherwise $N(u_5)\ge6$, so take the centered wedge, four more pieces meeting $B(p,u_4R_0)$ and a sixth meeting $B(p,u_5R_0)$. By Lemma~\ref{lem:geom}, the sum of their area fractions on $\partial B(p,R_0)$ would be at least
\[
 \alpha+4f(.08)+f(.32)>1.0003 .
\]

For every $p\in G_e$, at least one row of Table~\ref{tab:cases} gives the inequality
\begin{equation}\label{eq:local}
 \sum_t\lambda_t\gap_p(tuR_0)\ge b u^2 R_0^2 .
\end{equation}
The table gives the nonnegative weights left after omitting negative terms from the signed sums.
\begin{table}[ht]
\centering\small\setlength{\tabcolsep}{3.5pt}
\caption{Local bounds. Rows 2 and 3 require $N(u_3)=N(u_4)=4$.
Rows 4 and 5 require $N(u_4)=N(u_5)=5$. The parameters $s$ refer to the additional pieces at the larger of the two radii. Each pair $(t,\lambda_t)$ gives the radius factor and its weight.}
\label{tab:cases}
\begin{tabular}{@{}clllr@{}}
\toprule
Row & Case & $u$ & $(t,\lambda_t)$ & $b$\\
\midrule
1 & $N(u_3)\le3$ & $.02688$ & $(1,1)$ & $.074$\\
2 & Four, all $s\le .80$ & $.08$ & $(.55,.346),(1,.654)$ & $.009$\\
3 & Four, some $s>.80$ & $.064$ & $(.70,1)$ & $.010$\\
4 & Five, all $s\le .60$ & $.32$ & $(.30,.103),(.35,.382),(1,.515)$ & $.0015$\\
5 & Five, some $s>.60$ & $.192$ & $(.70,1)$ & $.010$\\
\bottomrule
\end{tabular}
\end{table}

By \eqref{eq:deficit}, $\gap_p(tuR_0)=u^2R_0^2D(t)$ at scale $uR_0$. If $N(u_3)\le3$, the first part of Lemma~\ref{lem:tests} gives row 1. If $N(u_3)\ge4$ and $N(u_4)\le4$, the same four pieces meet both balls. Each additional piece has $d\le u_3/u_4=.336$ in units of $u_4R_0$, since $n_1$ is a unit normal and the piece meets the inner ball. If every $s\le .80$, the $w_3$ estimate gives row 2.

If some $s>.80$, shrink the radius to $.80u_4R_0=.064R_0$. All four pieces remain since $.80u_4>u_3$. Divide both parameters by $.80$ and truncate $s$ at $1$. The indicated piece becomes a cap, and all first offsets are at most $.336/.80=.42$. The cap estimate gives row 3.

In the remaining case $N(u_4)=N(u_5)=5$. In units of $u_5R_0$ the four additional pieces have $d\le u_4/u_5=.25$. If each satisfies $s\le .60$, the bound for $w_4[D]$ gives row 4. Otherwise, shrinking to $.60u_5R_0=.192R_0>u_4R_0$ retains all five pieces, gives a cap and bounds the first offsets by $.25/.60<.42$. This gives row 5.

\subsection{Integrating the tests}
For $x\in V$ and $0<\sigma\le .32$ count all indexed edges for which $G_e\cap B(x,\sigma R_0)\ne\varnothing$. If any occur, every packing vertex is at distance at least $.04-\sigma R_0$ from $x$ by the triangle inequality. At most one edge per tetrahedron contributes since $2\sigma R_0<.16$. Put $\rho=(.04-\sigma R_0)\sqrt2/3$. Each contributing tetrahedron meets $B(x,\sigma R_0)$, so Lemma~\ref{lem:geom} gives an area fraction at least $f(z)$ on $\partial B(x,\rho)$, where
\[
 z=z(\sigma)=\frac{\sigma R_0}{\rho}=\frac{3\sigma R_0}{\sqrt2(.04-\sigma R_0)} .
\]
Here $z$ increases with $\sigma$ and $z(.32)<.4$. The spherical traces have disjoint interiors. Hence the count is at most $\lfloor 1/f(z)\rfloor$, which is bounded above by
\[
 M(\sigma)=
 \begin{cases}
 5 & (0<\sigma\le .08),\\
 6 & (.08<\sigma\le .1344),\\
 10& (.1344<\sigma\le .32).
 \end{cases}
\]
Indeed $f$ decreases on $[0,.4]$ by \eqref{eq:amin}. At $\sigma=.08,.1344,.32$ the values of $f(z)$ exceed $.172>1/6$, $.156>1/7$ and $.097>1/11$, respectively.

\begin{proof}[Proof of Theorem~\ref{th:upper}]
Let $V_0=\vol(V\cap C)$. Assume $n>0$, the empty packing being trivial. The sets $G_e$ are closed and the kernel is nonnegative and measurable. Splitting $V$ over translates of $C$ and applying Tonelli's theorem gives
\[
 \begin{aligned}
 I(\sigma)&=\sum_{e\in\mathcal E}\int_{G_e}\gap_p(\sigma R_0)\,\dd\mathcal H^1(p)\\
 &=\int_{V\cap C}\sum_{\gamma\in\Lambda}\sum_{e\in\mathcal E}
     \int_{G_e+\gamma} K_{\sigma R_0}(x-p)\,\dd\mathcal H^1(p)\,\dd x\\
 &\le \frac{M(\sigma)}{\pi}V_0 .
 \end{aligned}
\]
For the term over $C-\gamma$, translate $x$ and $p$ by $\gamma$. At each $x$ at most $M(\sigma)$ translated sets meet $B(x,\sigma R_0)$. Each contributes at most the full line integral $1/\pi$.

At a good point the five left sides of \eqref{eq:local}, each divided by its own $bu^2$, are nonnegative, and at least one is at least $R_0^2$. Integrating their sum over the $G_e$ and applying Lemma~\ref{lem:length} and the bound on $I(tu)$ gives
\[
 2nR_0^2\le\frac{V_0}{\pi}
 \sum_{\text{rows}}\frac{\sum_t\lambda_t M(tu)}{bu^2}
 \le\frac{375000}{\pi}V_0 .
\]
The respective bounds $93515$, $86806$, $122071$, $52474$ and $16277$ on the five summands add up to $371143<375000$. For each representative tetrahedron $T'$, summing $\vol((T'+\gamma)\cap C)$ over $\gamma\in\Lambda$ gives $v$, since the cells $C-\gamma$ partition space. Thus $W=nv+V_0$ by disjointness of interiors, and the preceding estimate gives
\[
 \frac{V_0}{nv}\ge\frac{2\pi R_0^2}{375000v}>5.05\cdot10^{-8}.
\]
Every such packing has density $nv/W=(1+V_0/(nv))^{-1}\le (1+5.05\cdot10^{-8})^{-1}<1-5\cdot10^{-8}$. The periodic densities $a_m/(3m^3)$ in the proof of Theorem~\ref{th:series} tend to $\dt$ since $c_m\dt\le D_m\le a_m/(3m^3)\le\dt$. They are unchanged by rescaling to unit edges. Passing to the limit proves \eqref{eq:upper}.
\end{proof}

\appendix
\section{Integer verification of Lemma~\ref{lem:tests}}\label{sec:integer}
To run the certificate with a C++17 compiler, use
\begin{verbatim}
g++ -O2 -std=c++17 disk_certificate.cpp -o verify
./verify
\end{verbatim}
The program stops on a failed comparison or an unresolved rectangle. It prints \texttt{PASS} when all four tests succeed.

\subsection{Elementary constants}
Take $N=20000$, $H=2000000$, $P=10^8$. The spatial unit is $1/N$. Truncating $P$ times $\pi,\theta,1/\sqrt8,\alpha$ down to integers gives, in that order,
\[
 314159265,\qquad 123095941,\qquad 35355339,\qquad 19591327.
\]
Use $\pi=16\arctan(1/5)-4\arctan(1/239)$ and $\theta=\pi/2-\arcsin(1/3)$. For $x=1/5,1/239$ the first twelve terms of the alternating arctangent series give a lower bound, with error at most $x^{25}/25$. In the arcsine series at $1/3$ the ratio of successive terms is less than $1/9$. The tail after twelve terms is therefore at most $9/8$ times the next term. Rational bounds for the square roots follow by squaring the endpoints.

\subsection{One disk}
Each test radius $t$ is a multiple of $1/N$. For $x\in N^{-1}\ZZ$, $x\ge0$, put $r=Ht$ and $j=H\min(x,t)$. Both are integers since $H/N=100$. Approximate $Pg_t(x)$ by
\[
 G=\left\lfloor\frac{2P}{H^2}
        \sum_{i=1}^j\left\lfloor\sqrt{r^2-i^2}\right\rfloor\right\rfloor .
\]
At each step the code decreases the previous integer ordinate until its square is at most $r^2-i^2$. This gives the exact inner floor because the ordinates are nonincreasing. The right-endpoint sum for the decreasing integrand underestimates $g_t(x)$ by at most $2t/H\le2/H$. Rounding the ordinates down costs at most $2j/H^2\le2/H$. Including the outer floor gives
\[
 0\le Pg_t(x)-G\le 4P/H+1=201.
\]
Odd extension preserves the absolute error. Here $H^2/P=40000$.

Write $A$ for the integer returned by \texttt{area}. The comparisons selecting \eqref{eq:area} or a branch of \eqref{eq:far} are exact. In \eqref{eq:area} the two primitive values contribute at most $402$ units of error. Since $t^2\le1$ and $|d^2+s^2-6ds|\le8$, truncating the two constants and dividing the resulting integer numerator by $N^2$ costs at most $10$ more. In the middle branch of \eqref{eq:far} both arguments are nonnegative. Each primitive is underestimated by at most $201$, so twice their difference has absolute error at most $402$. The last branch uses twice one primitive and a truncated multiple of $\pi$, giving error at most $404$. The zero branch is exact. In all cases
\[
 |A-2\pi P F_t(d,s)|\le 500.
\]
With $p_0=\lfloor P\pi\rfloor$ the bounds used in the proof are
\[
 \underline F_t=P^{-1}\max\!\left(0,\left\lfloor
       \frac{(A-500)P}{2(p_0+1)}\right\rfloor\right),\qquad
 \ov F_t=P^{-1}\left(1+\left\lfloor
       \frac{(A+500)P}{2p_0}\right\rfloor\right).
\]
Here $A+500\ge0$. If $A-500<0$, the maximum with zero cancels any difference between flooring and truncation toward zero. In \eqref{eq:dual} use $\ov F_t$ for positive weights and $\underline F_t$ for negative ones. Both sums $\sum\lambda t^2$ are positive. In all four final comparisons, replace $\alpha$ on the right by $19591328/P$ and round the scaled right side down. In $Q$, the lower bound $19591327/P$ for $\alpha$ gives an upper bound on the available area before taking the floor.

The large products use signed 64-bit integers. The ordinate sum is at most $H^2$. Before division by $N^2$ the angular numerator in \eqref{eq:area} has magnitude at most $(123095941+8\cdot35355339)N^2<2\cdot10^{17}$. The bound $0\le F_t\le1$ gives $|A|<2\cdot10^9$ and $(|A|+500)P<3\cdot10^{17}$. The scaled weights in \eqref{eq:dual} have magnitude below $1000$, so even after summation and multiplication by $k$ the absolute values are below $10^{13}$. Grid coordinates, array indices and midpoint sums fit in signed 32-bit integers.

\subsection{Certificate output}
The script \texttt{check\_constants.py} verifies the angular constants, the scalar inequalities of Section~\ref{sec:global} and the density conversion by rational arithmetic. The first and last rows use units of $P^{-1}$. For the middle rows the code stores $100t$ and $1000\lambda$ as integers and compares the two sides of \eqref{eq:dual} in units of $(1000P)^{-1}$. The leaf counts exclude discarded rectangles.
\begin{center}
\small\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}lrrr@{}}
\toprule
Test & Retained leaves & Largest left side & Allowed right side\\
\midrule
Two other pieces & & $72\,905\,301$ & $73\,008\,672$\\
Three other pieces & $1\,167\,506$ & $2\,738\,291\,361$ & $2\,738\,291\,386$\\
Four other pieces & $1\,495\,665$ & $8\,208\,079\,360$ & $8\,208\,079\,411$\\
Distinguished cap & & $38\,369\,946$ & $38\,400\,249$\\
\bottomrule
\end{tabular}
\end{center}

\section*{AI disclosure}
GPT-6.3 Astra provided the proof presented in this paper. The authors revised and formalized the proof.

\end{document}